\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,enumitem}
\usepackage[hidelinks]{hyperref}
\pdftrailerid{}
\hypersetup{pdfauthor={},pdfcreator={},pdfproducer={},pdftitle={Copy-Number Tree Mixture Deconvolution is NP-complete}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{conjecture}[theorem]{Conjecture}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cmax}{c_{\max}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\dd}{\nabla}
\newcommand{\CNTMD}{\textnormal{CNTMD}}
\newcommand{\dCNTMD}{\textnormal{d-CNTMD}}
\newcommand{\CNT}{\textnormal{CNT}}
\newcommand{\MPP}{\textnormal{MPP}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\cost}{\mathrm{cost}}
\title{Copy-Number Tree Mixture Deconvolution is NP-complete}
\author{}
\date{2 January 2027}
\begin{document}
\maketitle

\begin{abstract}
Zaccaria, El-Kebir, Klau and Raphael left the hardness of Copy-Number Tree
Mixture Deconvolution (\CNTMD) open in 2018. Given average copy numbers from several tumour
samples, can a prescribed number of integer clone profiles explain those averages
exactly, with a tree of evolutionary cost at most a given budget? An interval
event of signed amplitude $b$ costs $|b|$. We prove that this decision
problem is NP-complete. Strong NP-hardness holds even with a copy-number ceiling
of two, as many clones as samples and observations in $\{0,1,2\}$.

The proof uses the differences between neighbouring segments. As long as copy
numbers stay positive, an interval event changes these differences only at its
two ends. We use this fact to encode binary characters so that the minimum
tree cost equals rooted Hamming parsimony on every topology. Additional marker
rows force an exact fit to use one clone per sample. If each sample has $\ell_1$ error below $1/(\cmax+2)$, the markers still
determine the integer profiles up to permutation. Repeating the characters limits
how much the markers can affect the decision. Consequently, under a tree-cost
budget, no polynomial-time algorithm can approximate the minimum $\ell_1$
residual in \dCNTMD\ within any finite factor, including at zero optimum,
unless $\mathrm{P}=\mathrm{NP}$.

Lean~4 checks both directions of the reduction, the residual gap, the event
metric, the equivalence with bounded certificates and the fixed-tree recurrence.
The paper derives the complexity results from these statements.
\end{abstract}

\section{Introduction}

Bulk sequencing measures average copy numbers across cells. An observed copy number of one
at a segment could mean that every cell carries one copy, or that half the
cells carry two copies and the rest carry none. Measurements at that segment
alone cannot distinguish these explanations.

A clone is a population of cells with a common copy-number profile. Across
samples, the same clones may occur in different proportions. Their profiles
are related by amplifications and deletions of contiguous segments.
Zaccaria et al.~\cite{zaccaria2017,zaccaria2018} formalised Copy-Number Tree Mixture
Deconvolution (\CNTMD) as the joint inference of clone profiles, mixing
proportions and a tree of minimum evolutionary cost. The authors left its complexity open. A 2025 review~\cite{lu2025} still lists
the question as unresolved.

When the leaf profiles are given, the unmixed copy-number tree (\CNT) problem
is NP-hard~\cite{elkebir2017}. In \CNTMD, even integer observations need not
be leaf profiles. Example~\ref{ex:alias} gives two samples for which taking
the observed columns as leaves costs seven, while a fractional mixture costs
six. A reduction must therefore rule out cheaper choices of clones.
Our proof also gives an independent argument for \CNT\ hardness, avoiding
the step questioned by Yang, Yang and Hsieh~\cite{yang2019}.

\newpage
\noindent\textbf{Contributions.}
\begin{enumerate}[leftmargin=*,itemsep=1pt]
\item \textbf{\CNTMD\ is NP-complete} (Theorem~\ref{thm:main}). Hardness is strong and holds for
every fixed ceiling $\cmax\ge 2$ with $n=k$ clones and samples and $F\in\{0,1,2,\cmax\}^{m\times k}$.
\item \textbf{Noisy observations.} Under a tree-cost budget, \dCNTMD\ minimises the total absolute error. Distinguishing
residual $0$ from residual at least $1/(\cmax+2)$ is NP-hard. No polynomial-time finite-factor approximation of
the optimal residual is possible unless $\mathrm{P}=\mathrm{NP}$ (Theorem~\ref{thm:noisy}).
\item \textbf{The zero-free event metric.} On profiles without zeros, the minimum interval-event
cost is $\frac12\|\dd y-\dd x\|_1$, where $\dd$ takes adjacent-segment differences (Proposition~\ref{prop:metric}). This identity drives the
hardness proof. It also gives an independent proof that \CNT\ is NP-hard, with exact cost equality
on every topology (Lemma~\ref{lem:encoding}), and an exact fixed-topology algorithm that is linear
in the number of segments for fixed leaf count and cap (Proposition~\ref{prop:dp}).
\end{enumerate}

\paragraph{Idea of the reduction.}
Given binary strings of length $N$, find a tree with these strings at its leaves
and $0^N$ at its root that minimises the total number of bit changes along
its edges (rooted Hamming parsimony). Encode a bit by a segment
with two copies for $0$ and one for $1$. Place a two-copy spacer on either
side. At a leaf, the two jumps beside the segment record the bit with opposite
signs. Counting these jumps lets us charge for each bit even when a single
event spans several bits.

To make the encoded leaves identifiable in a mixture, give each sample a
marker with value zero in that sample and the maximum value in all others.
An average can equal either extreme only when every contributor has that value (Lemma~\ref{lem:purity}).
One event can affect both markers and bits, so we cannot simply add their costs.
Instead we repeat the bits often enough that a single extra bit change costs
more than the entire marker allowance.

\section{Model}\label{sec:model}

We use the single-chromosome model of~\cite{zaccaria2017,elkebir2017}.
A \emph{profile} $y\in\Z_{\ge0}^m$ gives the copy number of each of $m$ ordered
segments. We set $y_0=y_{m+1}=0$ to measure jumps at the two ends of the chromosome.

\begin{definition}[Events]
An \emph{event} is a triple $(s,t,b)$ with $1\le s\le t\le m$ and $b\in\Z$. Positive $b$ denotes an \emph{amplification} and negative $b$ a \emph{deletion}. Applied to $y$ it
produces $y'$ with $y'_\ell=\max(y_\ell+b,0)$ if $s\le\ell\le t$ and $y_\ell\ne0$, and
$y'_\ell=y_\ell$ otherwise. Its cost is $|b|$. A \emph{script} is a finite sequence of events,
and its cost is the sum of the event costs. We write $d(x,y)$ for the minimum cost of a script
transforming $x$ into $y$ ($+\infty$ if none exists).
\end{definition}

A segment at copy number $0$ is never changed again (\emph{zero absorption}).

\begin{definition}[Copy-number tree]
Let $\cmax\ge 2$. A \emph{copy-number tree} on $n$ leaves is a rooted full binary tree $T$ with $n$
leaves. Every internal vertex has two children. Every vertex $v$ carries a profile $y_v\in\{0,\dots,\cmax\}^m$, the root carries the \emph{diploid} profile $(2,\dots,2)$, and every edge $(p,c)$ carries a script transforming $y_p$ into $y_c$. Its cost
$\Lambda(T)$ is the total cost of all scripts. Given leaf profiles, $\OPT_{\CNT}$ denotes the minimum
cost over all copy-number trees with those leaves.
\end{definition}

The ceiling $\cmax$ applies only at tree vertices. Intermediate states along
an edge may exceed it.

\begin{definition}[\CNTMD, decision version]
\emph{Input:} for $m,k\ge1$, an observed sample matrix $F\in\Q_{\ge0}^{m\times k}$ and integers $n\ge1$, $\cmax\ge2$, $B\ge0$, all in
binary. \emph{Question:} are there a clone matrix $C\in\{0,\dots,\cmax\}^{m\times n}$, a nonnegative real mixing matrix
$U\in\R^{n\times k}$ whose columns sum to $1$, and a copy-number tree $T$ on $n$ leaves labelled by
the columns of $C$, such that $F=CU$ and $\Lambda(T)\le B$?
\end{definition}

The optimisation problem of~\cite{zaccaria2017} minimises $\Lambda(T)$ subject to $F=CU$.
\dCNTMD~\cite{zaccaria2017} instead minimises $\|F-CU\|_1=\sum_{s,p}|F_{sp}-(CU)_{sp}|$ subject
to $\Lambda(T)\le B$. We write $f_p$, $c_i$ and $u_p$ for the columns of $F$, $C$ and $U$.

\section{Results}

\begin{theorem}\label{thm:main}
\CNTMD\ is NP-complete. For every fixed $\cmax\ge2$ it is strongly NP-hard, even restricted to
instances with $n=k$ and $F\in\{0,1,2,\cmax\}^{m\times k}$.
\end{theorem}

\begin{theorem}\label{thm:noisy}
Fix $\cmax=e\ge2$. There is a polynomial reduction from an NP-complete problem to instances
$(F,n,e,B)$ of \CNTMD\ with the following properties. Each YES instance has a solution with
$\Lambda(T)\le B$ and $F=CU$. In each NO instance, every $(C,U,T)$ with $\Lambda(T)\le B$ satisfies
$\max_p\|f_p-Cu_p\|_1\ge 1/(e+2)$. Hence, unless $\mathrm{P}=\mathrm{NP}$, no polynomial-time
algorithm returns a feasible fit within a finite factor of the optimum of \dCNTMD\ if zero error is testable in polynomial time. Deciding $\|F-CU\|_1\le\delta$
is NP-hard for every $\delta\in[0,1/(e+2))$.
\end{theorem}

\section{Interval events away from zero}\label{sec:metric}

Shamir, Zehavi and Zeira~\cite{shamir2016} give a linear-time algorithm
for the distance between two profiles. To compare trees we need to know
which changes each edge pays for. If the final profile is positive, no
segment can have reached zero. Adding the same amount to two neighbouring
segments then leaves their difference unchanged. Only the two ends of the
interval contribute to the cost.

For $z\in\Z^m$ (with $z_0=z_{m+1}=0$) let $\dd z\in\Z^{m+1}$ be its boundary differences,
$(\dd z)_j=z_{j+1}-z_j$ for $0\le j\le m$. Write $z^+=\max(z,0)$ and $z^-=\max(-z,0)$
coordinatewise.

\begin{proposition}[zero-free metric]\label{prop:metric}
Let $x\in\Z_{\ge1}^m$.
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item If a script $\sigma$ transforms $x$ into some $y\in\Z_{\ge1}^m$, then
$\cost(\sigma)\ge\frac12\|\dd y-\dd x\|_1$.
\item For every $y\in\Z_{\ge1}^m$ there is a script of cost exactly $\frac12\|\dd y-\dd x\|_1$
consisting of at most $m$ amplifications followed by at most $m$ deletions. All of its
intermediate states lie between $\min(x,y)$ and $\max(x,y)$ coordinatewise.
\end{enumerate}
Hence $d(x,y)=\tfrac12\|\dd(y-x)\|_1$ on zero-free profiles. The same holds under a cap $\cmax$ on all states if both endpoints meet that cap.
\end{proposition}

\begin{proof}
(a) A segment that reaches $0$ stays at $0$, and $y$ has no zero. So no intermediate state has a
zero, the maximum in the event rule is never active, and every event $(s,t,b)$ adds exactly
$b\one_{[s,t]}$. The vector $\dd(b\one_{[s,t]})$ equals $+b$ at boundary $s-1$ and $-b$ at
boundary $t$, and is zero elsewhere. Its $\ell_1$ norm is therefore $2|b|$. The triangle inequality
along $\sigma$ gives the bound.

(b) For a nonnegative integer vector $w$ padded by zeros, let $s$ be its first positive
entry and $t\ge s$ the first index with $w_t>w_{t+1}$. If $w=0$ we are done. Otherwise both indices exist,
and $w_{s-1}=0$ while $0<w_s\le\cdots\le w_t$.
Subtract $a=\min(w_s,w_t-w_{t+1})$ on $[s,t]$. The entries there were at least $w_s$,
so the remainder stays nonnegative. Only the two endpoint jumps change, each losing
$a$ in magnitude. At least one nonzero jump disappears among boundaries $0,\ldots,m-1$.
Indeed if $t=m$ then $w_t\ge w_s$, so the left jump disappears. No new jump appears.
After at most $m$ steps the remainder vanishes. The interval amplitudes therefore sum to
$\|\dd w\|_1/2$.

Apply this decomposition to $z^+$ and $z^-$ for $z=y-x$. Use the positive intervals
as amplifications, then the negative intervals as deletions. At each segment only one
sign acts, so the path stays between its two positive endpoints. The identity
$|b-a|=|b^+-a^+|+|b^--a^-|$ applied at every boundary gives total cost
$\|\dd z\|_1/2$.
\end{proof}

\section{Copy-number trees on spacer encodings}\label{sec:encoding}

\paragraph{Source problem.} An instance of rooted maximum parsimony phylogeny (\MPP) consists of binary vectors
$b_1,\dots,b_k\in\{0,1\}^N$ ($k\ge2$) and an integer $h$. Assume $N\ge1$ and $0\le h\le kN$.
A negative threshold is trivially infeasible, and a larger threshold can be truncated
because assigning zero to all internal vertices costs at most $kN$.
For a rooted full binary tree $T$ with
leaves $1,\dots,k$, let $H_T(b)$ be the minimum total Hamming length over binary labellings of the
internal vertices with root $0^N$ and leaf $i$ labelled $b_i$. Then $H_T(b)=\sum_{s=1}^N h_s(T)$,
where $h_s(T)$ is the rooted parsimony length of character~$s$. The question is whether
$\min_T H_T(b)\le h$.

\MPP\ is NP-complete. Foulds and Graham~\cite{fouldsgraham1982} proved that the Steiner problem
in phylogeny is NP-complete. Given terminals $X=\{x_1,\ldots,x_k\}$ in the binary cube, take the bitwise XOR of each terminal with $x_1$,
which preserves Hamming distances and makes $0^N$ a terminal. Expanding the edges of any \MPP\
tree into hypercube geodesics gives a connected subgraph from which a spanning tree of no larger length can be extracted. Conversely, root a Steiner
tree at $0^N$, attach a zero-length pendant leaf at every terminal, prune non-terminal leaves,
suppress non-root degree-two vertices using the triangle inequality and resolve high-degree vertices with zero-length edges. This gives an
\MPP\ tree of no larger length. The root retains its own terminal leaf and at least one other branch.
Checking a labelled tree is polynomial in its explicit size. The same source is used in~\cite{elkebir2017}.

\paragraph{Encoding.} Put $\phi(a)=2-a$ for a bit $a$. For $\beta\in\{0,1\}^N$ let
\[
E(\beta)=\bigl(2,\phi(\beta_1),2,\phi(\beta_2),2,\dots,2,\phi(\beta_N),2\bigr)\in\{1,2\}^{2N+1}.
\]
The all-zero string encodes the diploid root, $E(0^N)=(2,\dots,2)$. For example,
$E(1,1)=(2,1,2,1,2)$. A single deletion across positions $2$ through $4$
of the diploid root would give $(2,1,1,1,2)$. It would change both character
sites but leave both jumps beside the middle spacer at zero. Any path to the
encoded leaf must still create those jumps.

Character $s$ sits at segment $2s$ and owns boundaries $2s-1$ and $2s$:
$(\dd E(\beta))_{2s-1}=-\beta_s$ and $(\dd E(\beta))_{2s}=+\beta_s$. The remaining boundaries are
$(\dd E(\beta))_0=2$ and $(\dd E(\beta))_{2N+1}=-2$, the same as for the root profile $(2,\dots,2)$.

\begin{lemma}[clamping]\label{lem:clamp}
Write $\mathrm{clamp}_{[\ell,u]}x=\min(\max(x,\ell),u)$. For integers
$a,b$ and $\ell\le u$,
$|\mathrm{clamp}_{[\ell,u]}a-\mathrm{clamp}_{[\ell,u]}b|\le|a-b|$. Consequently, if every leaf and
root value of a vertex labelling $g$ of a tree lies in $\{\ell,\dots,u\}$, then clamping all labels
to $[\ell,u]$ fixes those values and does not increase $\sum_{(p,c)}|g(c)-g(p)|$.
\end{lemma}

\begin{lemma}[\CNT\ equals Hamming parsimony]\label{lem:encoding}
For every $\cmax\ge2$, every $b_1,\dots,b_k$ and every topology $T$, the minimum cost of a
copy-number tree of topology $T$ with leaves $E(b_1),\dots,E(b_k)$ equals $H_T(b)$.
\end{lemma}

\begin{proof}
($\ge$) Fix such a copy-number tree. Every vertex has a leaf below it. Zeros are inherited by all
descendants, and the leaves are zero-free, so every vertex profile is zero-free.
Proposition~\ref{prop:metric}(a), summed over edges, gives
\[
\Lambda(T)\ \ge\ \tfrac12\sum_{j=0}^{2N+1}\ \sum_{(p,c)\in E(T)}\bigl|(\dd y_c)_j-(\dd y_p)_j\bigr|.
\]
Fix a character $s$ and the coordinate $j=2s$. The labelling $v\mapsto(\dd y_v)_j$ takes the value
$b_{i,s}$ at leaf $i$ and $0$ at the root. By Lemma~\ref{lem:clamp}, clamping it to $[0,1]$ yields
a binary labelling with the same leaf and root values and no larger edge sum. Hence the inner sum
is at least $h_s(T)$. The same argument applies to $j=2s-1$ after a sign change. Boundaries $0$ and
$2N+1$ contribute nonnegative amounts. So $\Lambda(T)\ge\frac12\sum_s2h_s(T)=H_T(b)$.

($\le$) Take a binary labelling $(\beta_v)$ attaining $H_T(b)$ and give vertex $v$ the profile
$E(\beta_v)\in\{1,2\}^{2N+1}$. On an edge $(p,c)$, apply the event
$(2s,2s,\phi(\beta_{c,s})-\phi(\beta_{p,s}))$ for each $s$ with $\beta_{p,s}\ne\beta_{c,s}$. Each
is a $\pm1$ change of a nonzero segment, so the edge cost equals the Hamming distance.
\end{proof}

\begin{corollary}\label{cor:cnt}
$\OPT_{\CNT}(E(b_1),\dots,E(b_k))=\min_T H_T(b)$. Hence \CNT\ is NP-hard for every fixed
$\cmax\ge2$, already on profiles with entries in $\{1,2\}$.
\end{corollary}

\begin{remark}
\cite{elkebir2017} separates character positions by walls of length $nk$ and bounds by a counting
argument the events that cross them. Lemma~\ref{lem:encoding} needs only one-segment spacers. It
gives equality of costs on every topology, and it does not use the step questioned
in~\cite{yang2019}.
\end{remark}

\section{Purity markers}\label{sec:purity}

\begin{example}[mixtures can be cheaper]\label{ex:alias}
Let $\cmax=2$, $f_1=(0,2,0)^\top$, $f_2=(0,1,0)^\top$ and $n=k=2$. Both leaves
are children of the diploid root $(2,2,2)$. There is no shared trunk edge.
The pure explanation $C=F$ costs $4+3=7$. To reach $f_1$, delete two copies at each
end separately. A deletion spanning both ends would remove copies from the
middle too, and restoring them would cost at least as much as the saving. For $f_2$, delete one copy
from all three sites and one more from each end. Two units of cost cannot
suffice, since both would have to delete at both ends and hence also in the middle.
The factorisation $c_1=(0,0,0)^\top$, $c_2=(0,2,0)^\top$ with $u_1=(0,1)^\top$ and
$u_2=(\tfrac12,\tfrac12)^\top$ also satisfies $F=CU$, and it costs $2+4=6$. An exhaustive search over all $729$ matrices $F\in\{0,1,2\}^{3\times2}$ finds
$24$ with distinct columns that admit such a strictly cheaper fractional factorisation. So \CNTMD\ does not simply reduce to \CNT\ on integral data.
\end{example}

Let $e=\cmax$. \emph{Marker rows} $a_1,\dots,a_k$ are rows of $F$ with $F_{a_q,p}=0$ if $p=q$
and $F_{a_q,p}=e$ otherwise.

\begin{lemma}[purity]\label{lem:purity}
Let $n=k$, let $F$ contain marker rows, and let $F=CU$ with $C\in[0,e]^{m\times k}$, $U\ge0$ and
column sums $1$. Then $U$ is a permutation matrix $\Pi$ and $C=F\Pi^\top$.
\end{lemma}

\begin{proof}
A convex combination of numbers in $[0,e]$ equals $0$ (resp.\ $e$) only if every term with
positive weight equals $0$ (resp.\ $e$). So every clone $i$ with $u_{ip}>0$ satisfies
$c_i(a_q)=F_{a_q,p}$ for all $q$. These marker fingerprints differ between samples, so the
supports $S_p=\{i:u_{ip}>0\}$ are pairwise disjoint. They are nonempty because each column sums
to $1$. Since there are $k$ of them inside a $k$-element set, $S_p=\{\pi(p)\}$ for a permutation
$\pi$. Then $u_{\pi(p),p}=1$ and $f_p=c_{\pi(p)}$.
\end{proof}

\begin{lemma}[robust purity]\label{lem:robust}
Let $n=k$, let $F\in\{0,\dots,e\}^{m\times k}$ contain marker rows, and let
$C\in\{0,\dots,e\}^{m\times k}$, $U\ge0$ with column sums $1$. If
$\|f_p-Cu_p\|_1<1/(e+2)$ for every $p$, then $C=F\Pi^\top$ for a permutation matrix~$\Pi$.
\end{lemma}

\begin{proof}
Fix $p$ and write $r_p=\|f_p-Cu_p\|_1$. Call clone $i$ \emph{good} for $p$ if
$c_i(a_q)=F_{a_q,p}$ for all $q$. For a marker row with target $0$, the residual is
$\sum_iu_{ip}c_i(a_q)\ge\sum_{i:c_i(a_q)\ne0}u_{ip}$, since unequal integers differ by at least
$1$. The case of target $e$ is symmetric. Summing over $q$, the total weight of clones that are not
good for $p$ is at most the marker residual, hence at most $r_p<1$. So some clone $\pi(p)$ is good
for $p$. Good sets of different samples are disjoint, as in Lemma~\ref{lem:purity}, so $\pi$ is a
bijection and $\pi(p)$ is the only good clone for $p$. Therefore $u_{\pi(p),p}\ge1-r_p$.

Suppose now $c_{\pi(p)}(s)\ne F_{s,p}$ in some row $s$. Since all values lie in $[0,e]$,
\[
|F_{s,p}-(Cu_p)_s|\ \ge\ u_{\pi(p),p}\cdot1-(1-u_{\pi(p),p})\,e\ \ge\ 1-(e+1)r_p\ >\ r_p,
\]
which contradicts $|F_{s,p}-(Cu_p)_s|\le r_p$. Hence $c_{\pi(p)}=f_p$.
\end{proof}

\section{The reduction}\label{sec:reduction}

An event may cross the boundary between the encoded characters and the markers.
For a lower bound we can discard the marker positions and keep the effect of
each event on the characters. The following lemma also applies when the retained
positions are scattered along the chromosome, as in Lemma~\ref{lem:normal}.

\begin{lemma}[projection]\label{lem:projection}
Let $P=\{p_1<\dots<p_r\}\subseteq\{1,\dots,m\}$. Restricting every vertex profile of a copy-number tree to
$P$, and every event $(s,t,b)$ to $\{q:s\le p_q\le t\}$ (an interval of indices, dropped if
empty), gives a copy-number tree for the restricted leaves of no larger cost.
\end{lemma}

\begin{proof}
The event rule acts on each segment separately. It depends only on that segment's value, on $b$,
and on whether the segment lies in $[s,t]$. So restriction commutes with every event. The root
stays diploid, the cap is preserved, and costs can only drop.
\end{proof}

\paragraph{Construction.} Fix $e=\cmax\ge2$ and an \MPP\ instance $(b_1,\dots,b_k;h)$. Let
\[
M=ek+2(e-2),\qquad R=M+1,\qquad b_i^R=b_ib_i\cdots b_i\in\{0,1\}^{RN}\ (R\text{ blocks}).
\]
The \CNTMD\ instance has $k$ samples, $n=k$, $\cmax=e$, $m=2RN+1+k$ segments and budget $B=Rh+M$.
Its columns are
\[
f_p=\begin{pmatrix}E(b_p^R)\\ \mu_p\end{pmatrix},\qquad (\mu_p)_q=\begin{cases}0&q=p,\\ e&q\ne p.\end{cases}
\]
Marker $q$ occupies row $a_q=2RN+1+q$. For fixed $e$, $M\le e(k+2)$ and $B\le (e(k+2)+1)kN+e(k+2)$.
Writing the $mk$ entries by the displayed rule takes polynomial time.
This bounds even the numerical values by a polynomial in the explicit source size.

\begin{proof}[Proof of Theorem~\ref{thm:main}, hardness]
Rooted parsimony is additive over characters, so $H_T(b^R)=R\,H_T(b)$ for every topology $T$.

\emph{(Source YES $\Rightarrow$ target YES.)} Let $H_T(b)\le h$. Take $C=F$ and $U=I$. Label the encoded block
as in Lemma~\ref{lem:encoding}, at cost $RH_T(b)\le Rh$. On the marker block, give every non-root internal
vertex the value $e$. On each edge leaving the root, first amplify all markers by $e-2$.
This costs $2(e-2)$ in total. On the edge entering each leaf $p$, delete all
$e$ copies at $a_p$. If the parent is the root, the deletion follows the
amplification on that same edge. The marker cost is $M$, so $\Lambda\le Rh+M=B$.

\emph{(Target YES $\Rightarrow$ source YES.)} Let $(C,U,T)$ satisfy $F=CU$ and $\Lambda(T)\le B$. By
Lemma~\ref{lem:purity} the leaves are exactly $f_1,\dots,f_k$ up to relabelling. By
Lemma~\ref{lem:projection}, restricting to the first $2RN+1$ segments gives a copy-number tree of
the same topology for the leaves $E(b_p^R)$ with cost at most $\Lambda$. By
Lemma~\ref{lem:encoding}, $RH_T(b)\le\Lambda\le Rh+M$. Since $M<R$ and $H_T(b)$ is an integer,
$H_T(b)\le h$.
\end{proof}

\begin{remark}[why replication]\label{rem:replication}
Let $\OPT_{\mathrm{src}}=\min_T H_T(b)$ and let $\OPT_{\mathrm{target}}$
be the least tree cost of an exact fit to the constructed data. The proof uses only
$R\OPT_{\mathrm{src}}\le\OPT_{\mathrm{target}}\le R\OPT_{\mathrm{src}}+M$.
Exact additivity can fail. With leaves $(0,0,2)$ and $(2,2,0)$, $e=2$, the first segment alone
costs $2$ and the two marker segments alone cost $4$, yet the combined instance also costs $4$,
because one deletion of $[1,2]$ serves both blocks. For the spacer construction with $R=1$ (no replication),
a unit-event search up to intermediate copy number $e+2$ gave
$\OPT_{\mathrm{target}}-\OPT_{\mathrm{src}}=2k=M$ for $e=2$ on all tested inputs
with $(k,N)=(2,1),(3,1),(4,1),(2,2)$. With $e=3$, $k=2$ and $N=1$, the difference is $5$ or $6$, below $M=8$. This leads to
Conjecture~\ref{conj:additive}.
\end{remark}

\section{Membership in NP}\label{sec:np}

Why does a proposed solution fit in a polynomial-size certificate?
The input in Section~\ref{sec:model} gives $B$ and $n$ in binary. Listing one event per unit of cost
or one leaf per clone could therefore take exponentially many bits. The mixing
weights present a different problem, since they may be real. We first shorten
the scripts, then bound the number of leaves we need to exhibit, and finally
choose rational weights of bounded bit length.

\begin{lemma}[script normal form]\label{lem:normal}
If $d(x,y)<\infty$, it is attained by a script with at most $m+2m(m+1)$ events.
\end{lemma}

\begin{proof}
Choose a minimum-cost script, which exists by well-ordering of the attainable integer
costs. At most $m$ events kill a previously positive segment. Retain these events.
In each intervening stretch, including the two ends, the set $A$ of positive sites is fixed.
If $A$ is empty discard the stretch. Otherwise restrict each event to $A$ as in
Lemma~\ref{lem:projection}. The surviving positions form an interval in
the order on $A$. Drop events that miss $A$ entirely. The two restricted
endpoints are positive, so Proposition~\ref{prop:metric} gives a replacement of no
greater cost with at most $2|A|$ events. Lift each interval to the interval between
its first and last original positions. Any extra sites are dead and remain unchanged.
Thus each replacement preserves the full endpoint and the next killing event remains
valid. Summing over at most $m+1$ stretches proves the bound.
\end{proof}

\begin{lemma}[clone count]\label{lem:count}
Let $N_0=k(m+1)+1$. For $n\ge N_0$, the instance with $n$ clones is a YES instance iff the
instance with $N_0$ clones is.
\end{lemma}

\begin{proof}
Split a leaf into a cherry with two identical children, give the new copy zero usage,
and use empty scripts on both new edges. Repetition proves the upward implication.

For the converse, retain at most $m+1$ profiles for each sample by
Carath\'eodory's theorem, choosing one representative leaf for each distinct retained
profile. At most $k(m+1)$ leaves are now used. Keep the paths to these leaves.
If one root branch is missing, add a diploid leaf on that side with zero usage and
an empty script. Suppress every remaining non-root vertex with just one child,
concatenating its two incident scripts. The root stays diploid, surviving vertex
labels remain capped, and the total cost cannot increase. The resulting full binary
tree has at most $N_0$ leaves. Duplicate leaves to reach $N_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, membership]
Set $n^*=\min(n,N_0)$ (Lemma~\ref{lem:count}).
A certificate consists of a topology on $n^*$ leaves, the integer vertex profiles, and for every
edge a script of at most $m+2m(m+1)$ events (Lemma~\ref{lem:normal}) with signed amplitudes
written in binary. Each has absolute value at most $B$ because the total cost is at most $B$. It also contains a rational $U$, chosen as a basic solution, whose entries
have polynomial bit length.
Indeed choose a minimum-support representation of each sample.
The corresponding columns of $\binom{C}{\one^\top}$ are independent, since moving along
a dependence until a coefficient vanishes would reduce the support. For support size $d$
choose $d$ independent rows. Clear the right-hand denominators using their product $Q$,
whose bit length is bounded by the total input length plus one. Cramer's rule gives
denominators dividing $Q$ times the absolute determinant of the integer minor, at most
$Q d!\cmax^d$ by expansion. Numerators after reduction are no larger since weights
belong to $[0,1]$. Unused weights are zero. The verifier replays all scripts
(intermediate values are at most $\cmax+B$), and checks the root, the caps, the cost bound and
the nonnegativity and unit column sums of $U$, and $F=CU$ in exact rational arithmetic.
\end{proof}

\section{Noisy observations}\label{sec:noisy}

With a small residual the mixing weights may be fractional. The reverse
reduction needs only the identities of the leaves, which the markers still determine.

\begin{proof}[Proof of Theorem~\ref{thm:noisy}]
Use the instances of Section~\ref{sec:reduction}. YES instances have a solution with $F=CU$ and
$\Lambda\le B$. Suppose a NO instance had $(C,U,T)$ with $\Lambda\le B$ and every column residual
below $1/(e+2)$. The instance is integral and contains marker rows, so Lemma~\ref{lem:robust}
gives $C=F\Pi^\top$. The leaves of $T$ are then exactly the columns of $F$, and the target-to-source direction
of the proof of Theorem~\ref{thm:main} (which uses only the leaves, projection and
Lemma~\ref{lem:encoding}) gives $H_T(b)\le h$, a contradiction.

An all-diploid tree with empty scripts is feasible for every budget.
The residual attains its minimum because there are finitely many attainable
leaf matrices and the allowed weights form a compact set. Since
$\|F-CU\|_1=\sum_p\|f_p-Cu_p\|_1$, the minimum is zero on YES instances
and at least $1/(e+2)$ on NO instances. Every threshold $\delta$ in the
stated range separates the two cases.

A finite multiplicative guarantee must also hold when the optimum is zero.
In that case the returned fit must have error at most $\alpha\cdot0=0$.
On a NO instance every feasible fit has positive error. Thus a polynomial-time
algorithm returning such a fit, with output encoded so that zero error can be
tested exactly in polynomial time, would decide \MPP\ in polynomial time.
\end{proof}

\section{A tractable regime}\label{sec:dp}

Proposition~\ref{prop:metric} also has a positive consequence. When the leaves are zero-free, all
vertex profiles are zero-free. The minimum cost for given vertex labels is then
$\frac12\sum_{j=0}^{m}\sum_{(p,c)}|(\dd y_c-\dd y_p)_j|$, and the term for boundary $j$ depends
only on the labels at segments $j$ and $j+1$.

\begin{proposition}\label{prop:dp}
For a fixed topology $T$ on $n\ge2$ leaves with zero-free leaf profiles in $\{1,\dots,\cmax\}^m$, the
minimum cost of a copy-number tree of topology $T$ can be computed by a left-to-right dynamic
program. Its states are the $\cmax^{\,n-2}$ joint labels of the non-root internal vertices at one
segment. It runs in time $O(m\,n\,\cmax^{\,2(n-2)})$. In particular, \CNT\ with zero-free leaves is
fixed-parameter tractable in $(n,\cmax)$ and linear in~$m$.
\end{proposition}

\begin{proof}
A full binary tree with $n$ leaves has $n-1$ internal vertices.
The root is fixed at two, leaving $n-2$ labels to choose at each segment.
Internal vertices are zero-free and capped by $\cmax$, so their labels range over
$\{1,\dots,\cmax\}$. By Proposition~\ref{prop:metric} each edge costs exactly
$\frac12\|\dd(y_c-y_p)\|_1$, realised within the cap. Process segments $1,\dots,m$. Store, for each
joint label of the non-root internal vertices at segment $\ell$, the minimum cost of all boundaries
$j<\ell$. Each transition adds the term for boundary $\ell-1$, which costs $O(n)$ to evaluate. Initialise with the zero padding at position $0$ and
add the final boundary against zero at $m+1$ before minimising over the last states.
The time bound counts arithmetic operations with constant-time access to labels. For $n=1$ the sole leaf must be diploid.
For unknown topologies, enumerate the $(2n-3)!!$ rooted topologies.
\end{proof}

For a fixed topology $T$, dropping the requirement that the boundary labels come from profiles with values in
$\{1,\dots,\cmax\}$ decouples the coordinates. This gives a lower bound computable in $O(mn)$ time by
$m+1$ one-dimensional parsimony problems. Neither statement extends directly to \CNTMD, where $C$
is unknown and may contain zeros.

\section{Verification}\label{sec:verification}
\paragraph{Formal scope.}
The \href{https://github.com/lixiviant-ai/palomar-cntmd-complexity/tree/dd41f2b64cd72acc470398a865d1894842a9799d}{Lean~4.35 proofs} use Mathlib~4.35. The table lists all 17 statements in \texttt{CNTMD.Registry}.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Paper & Lean declaration\\
\midrule
Theorem~\ref{thm:main}, threshold & \texttt{capped\_reduction}\\
Theorem~\ref{thm:main}, reduction & \texttt{reduction\_iff}, \texttt{reduction\_bounds}\\
Theorem~\ref{thm:noisy}, error and tolerance & \texttt{no\_instance\_gap}, \texttt{tolerance\_iff}\\
Theorem~\ref{thm:noisy}, test for zero error & \texttt{factor\_test}\\
Proposition~\ref{prop:metric}, distance and path bounds & \texttt{zero\_free\_metric}\\
Lemma~\ref{lem:encoding}, fixed topology & \texttt{spacer\_equivalence}\\
Lemmas~\ref{lem:purity} and~\ref{lem:robust}, marker recovery & \texttt{purity}, \texttt{robust\_purity}\\
Lemma~\ref{lem:normal}, short scripts & \texttt{bounded\_certificate}\\
Lemma~\ref{lem:count}, support and leaf count & \texttt{sparse\_pool}, \texttt{clone\_count}\\
Theorem~\ref{thm:main}, membership & \texttt{rational\_certificate}, \texttt{certificate\_iff}\\
Proposition~\ref{prop:dp}, states and recurrence & \texttt{state\_count}, \texttt{fixed\_threshold}\\
\bottomrule
\end{tabular}
\end{center}

Lean represents a profile by an integer-valued function on the natural numbers.
Only positions $1$ through $m$ matter. The metric theorem sets the other values
to zero. An event acts on a set containing every position between any two of
its members. Within the chromosome this gives either a legal interval or an
empty set. Dropping an empty event preserves the profile and cannot increase
the cost. Conversely, every legal interval has this representation.

The reduction uses $k\ge2$ clones for $k$ samples. To check both outcomes on
the same data, take $k=e=2$, $N=1$ and leaf bits $0,1$. Then $M=4$ and $R=5$.
For $h=1$, five singleton deletions and two marker deletions of amplitude two
give an exact fit at cost nine (\texttt{CNTMD.Example.feasible}).
For $h=0$, each fit within budget four has at least one sample with error at least $1/4$
(\texttt{CNTMD.Example.separated}).

The reduction and recurrence use numbered vertices.
Lean builds certificate trees recursively from a leaf or two child trees.
For at least two leaves, numbering such a tree gives the first representation. Conversely, following
the two children at each internal vertex gives the second. In either case
each sample lies in the convex hull of the leaves exactly when it admits
nonnegative weights summing to one. The certificate records integer numerators
and a common denominator per sample. The recurrence stores twice the cost
to avoid fractions.

The correspondence between tree representations, the classical source
problem and its rooted conversion, the sign ordering in Proposition~\ref{prop:metric},
bit lengths, running times and complexity-class deductions are arguments on paper.

\paragraph{AI assistance.} The author directed the research using Gemini Neon and GPT Astra 6.3
as the main AI tools. GPT-6 in Codex extended the Lean proofs and prepared this revision.
No independent human verification of statement alignment is claimed.

\paragraph{Exact computation.} We used enumeration and breadth-first search over unit events. The searches limited intermediate copy numbers to $\cmax+2$ unless otherwise stated. These finite tests supplement the proofs.
\begin{itemize}[itemsep=1pt]
\item Proposition~\ref{prop:metric} on $7\,636$ ordered positive pairs, using $\cmax=3$ for $m=1,2,3,4$ and $\cmax=2$ for $m=4$. Raising the search limit to $\cmax+4$ gave the same distances.
\item Lemma~\ref{lem:encoding} on $4\,292$ instance--topology pairs. At cap two we used $k=2,3$ for $N=1$ and $k=2,3,4$ for $N=2$. At cap three we used $k=3$ for both lengths.
\item Lemma~\ref{lem:purity} on all $3^{10}=59\,049$ matrices
$C\in\{0,1,2\}^{5\times2}$ for each of the four ordered pairs of single bits
encoded with two marker rows ($m=5$, $n=k=\cmax=2$). All eight feasible pairs $(F,C)$
matched up to column permutation.
\item Example~\ref{ex:alias}.
\item Proposition~\ref{prop:dp} on $330$ instance--topology pairs from $60$ random trials.
\end{itemize}
An independent script checker replays the YES witness of the full construction (with $R=M+1$) on
$40$ random \MPP\ instances, with up to $114$ segments and $\cmax\in\{2,3\}$.

\section{Discussion and open problems}

The character block stays positive, so we can count changes at its boundaries.
The markers identify the leaves, but a single deletion can serve both blocks. At ceiling two the markers start at their maximum value. Must their
deletions still cost an additional two per leaf?

\begin{conjecture}\label{conj:additive}
For $\cmax=2$ and the construction of Section~\ref{sec:reduction} with $R=1$ (no replication),
$\OPT_{\mathrm{target}}=\OPT_{\mathrm{src}}+2k$.
\end{conjecture}

If Conjecture~\ref{conj:additive} holds, one copy of the characters suffices in place of $R=2k+1$.
The reduced matrix would then have $(2N+1+k)k$ entries, of which $k^2$
are markers. When $k\gg N$, the markers alone outnumber the $kN$ source bits,
limiting direct transfer of fine-grained lower bounds.

One might try to replace a final zero by a free integer $w\le0$ and evaluate
the boundary formula. This loses information about when the segment reached
zero. For example, deleting two copies at the middle site and then amplifying
the whole interval gives
\[
(2,2,2)\xrightarrow{(2,2,-2)}(2,0,2)\xrightarrow{(1,3,+1)}(3,0,3).
\]
The cost is three, which is minimal since the middle site needs two units of
deletion and the ends need at least one unit of amplification. The amplification
leaves the middle site at zero. The proposed formula instead gives
$\min_{w\le0}\frac12\|\dd((3,w,3)-(2,2,2))\|_1=4$.

Further open questions:
\begin{itemize}[itemsep=1pt]
\item How hard is \CNTMD\ for a fixed number $k$ of samples? Our reduction lets $k=n$ grow.
\item How hard is \CNTMD\ for strictly positive $F$? Clone profiles may still contain zeros, but observations cannot use the lower extreme $0$.
\item How closely can one approximate the tree cost $\Lambda$ itself?
\item How does complexity change with a mandatory normal clone, unknown purity or ploidy scaling, allele-specific copy numbers or whole-genome duplication?
\end{itemize}

\end{document}